\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\F}{\mathcal F}
\newcommand{\D}{\mathcal D}
\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\bd}{\partial}
\newcommand{\up}{\mathcal P}
\newcommand{\ks}{\kappa}
\title{Frankl's conjecture at cube density $3/50$}
\author{Christopher D. Long}
\date{26 December 2026}
\hypersetup{pdftitle={Frankl's conjecture at cube density 3/50},pdfauthor={Christopher D. Long}}
\begin{document}
\maketitle
\begin{abstract}
We prove that a union-closed family on its nonempty union has
a point in at least half its sets if the family, with the empty set
adjoined, occupies at least $3/50$ of the cube. The conclusion
extends to inclusion-increasing weights of normalized density at
least $3/50$. The majority is strict except for the families of
all unions of blocks of a partition with constant weights. We
apply a truncation to Aguilera's transfer inequality and use each
successive shadow to control omissions in earlier sections. The
numerical part of the proof uses a certificate checked by rational
arithmetic.
\end{abstract}

\section{Introduction}
A family $\F$ of distinct finite sets is union-closed if $A\cup B\in\F$
whenever $A,B\in\F$. We take the ground set to be $I=\bigcup\F$ and
assume $1\le n=|I|<\infty$. Frankl's conjecture asks whether some
point belongs to at least half the members of every such family.
Call a family a \emph{partition algebra} if its members are precisely
the unions of arbitrary subcollections of one partition of $I$.

\begin{theorem}\label{main}
Suppose $\F$ is union-closed. If
\[
 |\F\cup\{\varnothing\}|\ \ge\ (3/50)2^n,
\]
some point belongs to strictly more than half the sets in $\F$,
unless $\F$ is a partition algebra.

More generally, let $V>0$ on $\F$ satisfy $V(A)\le V(B)$ for $A\subseteq B$
and $V(I)=1$. If $2^{-n}\sum_{A\in\F} V(A)\ge 3/50$, some point has
weighted frequency greater than $1/2$, unless $\F$ is a partition
algebra and $V$ is constant.
\end{theorem}

Every point in an exception has frequency $1/2$. A partition into $r$
blocks gives density $2^{r-n}$, so precisely the cases $n-r\le4$
meet the density threshold. For example, at $n-r=4$ the density is
$1/16$. This explains the need to include these cases as soon as the
threshold falls below $1/16$.

For the half-frequency conclusion, sufficient cube densities include
$2/3$ by Balla, Bollob\'as and Eccles \cite{bbe},
$2/3-1/104$ by Eccles \cite{eccles} and $1/2-c$ for an absolute
$c>0$ by Karpas \cite[Theorem~1.4]{karpas}. The bounds $17/48$ and
$8/25$ in \cite{density,eight} use Fourier analysis. Aguilera
\cite[Theorem~1]{ag} reached $5/48$, including for increasing
weights. For a related result on product measures see Gendler
\cite[Theorem~2.6]{gendler}.

The unweighted strict conclusion gives Poonen's strengthening
\cite{poonen} in this density range. For its separating formulation
see Bruhn and Schaudt \cite[Conjecture~14]{survey}. Identifying
points that occur in the same sets gives a separating family,
which is a power set precisely when the original family is a
partition algebra. The equivalence of the unrestricted
strict and non-strict conjectures \cite[Theorem~1]{equality} uses a
construction that can enlarge the ground set. Here we prove the
strict conclusion directly at the stated density.

We use Aguilera's ordering by small shadows and his method of
transferring a sign sum to the boundaries of generator classes. We keep track of how these
boundaries
are distributed over the different class sizes. A truncation that
fully counts classes of size at most $\ell$ also counts part of every
class of size between $\ell$ and $2\ell$. The linear factor in
Lemma~\ref{transfer} is useful even when most of the mass lies above
the truncation. We also use information from the \emph{next} shadow,
which restricts every remaining coordinate at once.

Our proof gives the following quantitative version. Throughout put
\[
 L=4/3,\qquad P=5759/96000<3/50 .
\]

\begin{theorem}\label{margin}
If every point has frequency strictly below half in $\F$, put
$m=|\F\cup\{\varnothing\}|$ and let $\epsilon$ equal $1$ for odd $m$
and $2$ for even $m$. For $n\ge9$ we have
\begin{equation}\label{size}
 m\le P2^n-\frac{4n+L-20+R_n}{3L}
       -\frac{(\epsilon-1)(n-1)}{L},\qquad
 R_n=\sum_{t=5}^{n-2}(L+t-5)(2^{n-t}\bmod 3).
\end{equation}
In particular, on $16$ points the bounds on odd and even $m$ are
$3897$ and $3886$, respectively.
\end{theorem}

\section{Shadows and boundaries}\label{setup}
Complementing the members gives an intersection-closed family $\D$
containing $\varnothing$. Its rows $X$ have weights $W(X)=V(I\setminus X)$
nonincreasing under inclusion, with $W(\varnothing)=1$. Write
$\alpha=2^{-n}\sum_{X\in\D}W(X)$. Absence of a strict majority says
that every coordinate has nonnegative sign
\[
 t_i=2^{-n}\sum_{X\in\D}W(X)(2X_i-1),\qquad X_i=\one_{\{i\in X\}} .
\]
We use the same notation on other cubes with the dimension and
weights understood.

On a $d$-cube write $\mu$ for uniform measure, $y+i=y\cup\{i\}$
and $y-i=y\setminus\{i\}$. For an edge
$y\to y+i$ with $i\notin y$, let $\Delta_i v(y)=v(y+i)-v(y)$.
Let $\bd_i v$ and $\up_i v$ be the sums of $|\Delta_i v|$ and
$(\Delta_i v)_+$, respectively, over these edges, divided by $2^d$.
Sum over directions for $\bd v,\up v$, and use an indicator for a set.
An increasing function has $\up v=\bd v$. A nonnegative function
satisfies $\bd v=\int_0^\infty\bd\{v>s\}\,ds$ by summing on edges.

Let $f(j)=\sum_{b=0}^{j-1}\operatorname{popcount}(b)$, where
$\operatorname{popcount}$ counts ones in binary. The cube edge
isoperimetric theorem \cite{harper} gives at most $f(j)$ internal edges
among $j$ vertices. In particular the least boundary at density
$z=j/2^d$ is
\[
 \phi(z)=2^{-d}(dj-2f(j)).
\]
We use the same $\phi$ at every dyadic argument, since adding unused
bits preserves this formula. Binary initial segments attain the
minimum. Splitting them in half and using complementation gives
\begin{equation}\label{harper}
 \phi(1-z)=\phi(z),\qquad
 \phi(z)=z+\tfrac12\phi(2z)\quad(0\le z\le1/2).
\end{equation}
We recall two consequences from \cite[Lemmas~4--5]{ag}.
\begin{equation}\label{small}
 \phi(z)\ge z\quad(z\le2/3),\qquad
 \phi(z)\ge 2z\quad(z\le1/3).
\end{equation}
Indeed, induct on dimension for the two assertions together.
The first holds immediately up to $1/2$. For $1/2<z\le2/3$
apply the recurrence at $1-z$ and the second assertion at $2z-1$.
For $z\le1/3$ use the first assertion at $2z$. Dimension zero is
immediate.

For $0\le b\le1/3$ let $c(b)$ be the largest $c\in[0,1]$ such that
$\phi(z)\ge cz$ at every dyadic $z\le1-b$. This is nondecreasing
and $c(1/3)=1$. We can use any smaller nonnegative constant as well.

\begin{lemma}[After Aguilera {\cite[Lemma~8]{ag}}]\label{compression}
If $h\ge0$ vanishes off an increasing event $F$ of measure at most
$1-b$, then $\up h\ge c(b)\E_\mu h$.
If $b=1/3$, $h$ is positive throughout $F$, and equality holds,
then $\bd F=\mu(F)$.
\end{lemma}
\begin{proof}
For each direction in turn, average each decreasing pair of values,
leaving all other pairs alone. This preserves mass and the positive
variation in that direction. The pair map $U$ is coordinatewise
monotone and preserves sums. Hence for two pairs $a,b'$ the sum of
the positive parts of $U(a)-U(b')$ is at most the sum of
$U(a\vee b')-U(b')$, equal to the sum of the positive parts of
$a-b'$. Apply this on squares. No other positive variation increases,
and directions already increasing remain increasing.
The final function is increasing and still supported on $F$.
Integration over superlevel sets proves the inequality. With full
support on $F$ initially, the support stays exactly $F$. If nonempty,
it is a superlevel set for an interval of positive length, so equality
requires $\bd F=\mu(F)$ in the stated case.
\end{proof}

\section{A transfer inequality with truncation}
Let $E$ be a nonempty intersection-closed family on $d$ bits. It may
be a section, with no assumption on its bottom or top. Its shadow
is $K=\downarrow E$. For $y\in K$ let $x(y)$ be the intersection of
the rows containing $y$. Each $y$ with $x(y)=X$ is a generator of
$X$. Denote the number of these generators by $J_X$.
For $X\subseteq Z$ in $E$, adjoining $Z\setminus X$ maps generators
of $X$ injectively to generators of $Z$. In particular $J_X\le J_Z$.

Give $E$ any positive nonincreasing weights $W$. On $K$ define
\[
 v(y)=W(X)/J_X,\quad O(y)=X\setminus y,\quad X=x(y).
\]
Set $v=0$ and $O=\varnothing$ outside $K$. This $v$ is decreasing.
Each generator class has total weight $W(X)$, so
\begin{equation}\label{sign}
 t_i=2\E_\mu[v(y)\one_{\{i\in O(y)\}}]-\bd_i v.
\end{equation}
In fact the generator sign is $-\bd_i v$, and changing the generator
to its closure adds two for each omitted bit.

For $\lambda\ge0$ define
\begin{align*}
 v_\lambda(y)&=W(X)(1/J_X-\lambda)_+,\\
 w_\lambda(y)&=v(y)\min\{1,(2-\lambda J_X)_+\},
\end{align*}
again extended by zero. Both are decreasing. For a deletion of $i$
from $y$ count each $j\in O(y)$ lost from the closure, and put
\[
 B_{ij}(\lambda)=\E_\mu\!\left[w_\lambda(y)
 \one_{\{i\in y,\ j\in O(y),\ j\notin x(y-i)\}}\right].
\]
Only $y\in K$ with $i\in y$ enter this definition.

\begin{lemma}\label{transfer}
For every direction $i$ and every $\lambda\ge0$,
\begin{equation}\label{trunc}
 \bd_i v_\lambda\ \ge\ 2\sum_j B_{ij}(\lambda).
\end{equation}
\end{lemma}
\begin{proof}
We adapt the grouping by destination in \cite[Lemma~7]{ag}. Ignore
exits from $K$ and edges internal to a class. Each other edge in
direction $i$ starts at a generator of a row $X$ omitting $i$ and
ends at a generator of $Z=x(X+i)$. Every generator of $X$ gives
such an edge since every row containing it also contains $X$.
Call this an arrow $X\to Z$. Write $j=J_X$, $k=J_Z$,
$h=|Z\setminus(X+i)|$, $u=j/k$ and $r=\lambda k$.
Exactly $h$ omitted bits are lost upon deletion at the upper end.
In units of $2^{-d}W(Z)$ the arrow contributes at least
\[
 (1-ru)_+-u(1-r)_+
\]
to the left of \eqref{trunc}, by $W(X)\ge W(Z)$. Its required
contribution on the right is $2hu\min(1,(2-r)_+)$.

One has $2^h j\le k$ since any subset of the $h$ bits can also be
adjoined after $i$. If $Z-i\notin E$, adjoining all $h$ bits without
$i$ also gives a generator of $Z$ for each generator of $X$. Its
closure contains $Z-i$ and is contained in $Z$. Thus
$1/u\ge 2^h+1\ge 2h+1$. The comparison follows for $r\le1$ from
$1-u\ge2hu$ and on $[1,2]$ by linearity of $1-ru$ against
$2hu(2-r)$, using $u\le1/2$. For $r\ge2$ the claim is automatic.

If $Z-i\in E$, every generator of $Z$ contains $i$. Deleting it
partitions the generators by their lower rows, so the $u$'s of the
incoming arrows sum to one. Exactly one arrow has $h=0$, from $Z-i$.
Write $q$ for the number of others. Each has $2hu\le1$.
For $r\le1$ the total contribution is at least $q$. For
$1\le r\le2$ and $q\ge1$ it is at least
$q+1-r\ge q(2-r)$. If $q=0$ or $r\ge2$ there is nothing to pay.
Summing over destinations proves the lemma.
\end{proof}

Suppose that for some $j$ and all $y\in K$ omitting $j$, membership
of $j$ in $O(y)$ is equivalent to $y\in F_j$ for an increasing event
on the other bits. Then
\begin{equation}\label{column}
 \sum_i B_{ij}(\lambda)\ \ge\
 c(b)\E_\mu[w_\lambda(y)\one_{\{j\in O(y)\}}]
 \qquad\text{if }\mu_{-j}(F_j)\le1-b .
\end{equation}
Indeed apply Lemma~\ref{compression} to $w_\lambda(y)\one_{F_j}(y)$
on $y_j=0$. A positive jump occurs precisely on entry to $F_j$
at an upper endpoint of positive weight, and equals that weight.
Both sides on this face acquire the same factor $1/2$ in the full
cube. The same reasoning works after fixing other bits and counting
jumps only in the unfixed directions, provided the measure condition
holds on each such face.

\section{Which shadows control a section?}\label{ordering}
Return to $\D$. For a prefix $A\subset I$ and $j\notin A$ set
\[
 K_j^A=\{y\subseteq I\setminus(A\cup\{j\}):
       A\cup y\subseteq X\text{ for some }X\in\D\text{ omitting }j\},
 \qquad k_j^A=\mu(K_j^A).
\]
At each step choose a minimizer $t$ of $k_j^A$ among the remaining
points if the minimum is less than $1/3$. Label points by order of
choice, so $A=[t-1]$. Define the section and its shadow density by
\[
 E_t=\{x\subseteq\{t+1,\dots,n\}:[t-1]\cup x\in\D\},
 \qquad \ks_t=\mu(\downarrow E_t)=k_t^A .
\]
The first missing point of every row other than $I$ identifies its
section if the order is completed.

\begin{lemma}\label{order}
Suppose all signs of $\D$ are nonnegative.
\begin{enumerate}
\item If the process stops with $S=I\setminus A$ nonempty, then
$t_i=0$ for $i\in S$ and $B_{ij}(0)=0$ whenever $i\in S$, $j\in A$,
using $\D$ for the generator law. In particular, strictly positive
signs give a complete order.
\item In a chosen section $E_t$, the events in \eqref{column} can be
taken with
\[
 b=\ks_t,\qquad\text{or with } b=\max(\ks_t,\ks_{t+1})
 \text{ if the next point is chosen.}
\]
The same choice works for every order ideal of $E_t$.
\end{enumerate}
\end{lemma}
\begin{proof}
For the first assertion we use the proof of \cite[Lemma~9]{ag}.
For any $j\in S$, the forcing event on the full face $y_j=0$
is the complement of $K_j^\varnothing$ on the shadow. Fixing a
trace $a\subseteq A$ gives an event on $S-j$ of measure at most
$1-k_j^A$, because using the full trace $A$ can only enlarge it.
At a stop, \eqref{column} with $b=1/3$ therefore holds with the sum
over $i\in S$. Sum \eqref{sign} for $i\in S$ and apply
\eqref{trunc} at zero. The columns in $S$ already account for the
whole positive term, so
\[
 0\le\sum_{i\in S}t_i\le-2\sum_{i\in S,\ j\in A}B_{ij}(0).
\]
This proves the assertions at a stop.

For the second assertion fix $j>t$. For $y\in\downarrow E_t$
omitting $j$, the point $j$ is absent from the closure in $E_t$
exactly when $y\in K_j^A$ with bit $t$ fixed to zero. In the reverse
direction intersect a witnessing row omitting $j$ with a row
witnessing $y\in\downarrow E_t$ to ensure that $t$ is absent too.
The zero face of the downset $K_j^A$ has density at least $k_j^A$
and at least the density $k_j^{A\cup\{t\}}$ of its one face.
The minimizing rule gives the two claimed bounds. If an ideal
retains a row, it retains the closure of every subset of the row,
so the same events work on the smaller shadow.
\end{proof}

For a complete order the last two sections are empty, since a nonempty
shadow on at most one bit has density at least $1/2$. Also every
nonempty $E_t$ contains $\varnothing$. Indeed, $\ks_t>0$ implies that
each $j>t$ is omitted by some row containing $A$. Intersect these
rows with a row giving the first zero $t$.

\section{Bounding the score of a section}\label{scores}
For a section with $d$ remaining coordinates, let $m_E$ be its total
weight divided by $2^d$ and define
\[
 S_E(a)=a m_E+\sum_{i=1}^d t_i .
\]
Use the inherited weights on the section. It suffices to bound the
score for uniform weights on every ideal obtained by retaining rows of
weight at least $s$, $0<s\le1$, then integrate in $s$. The empty ideal
has score zero. For now let $E$ denote a nonempty such ideal.

Let $x_j$ be the fraction of the whole $d$-cube consisting of generators
whose class has size $j$. Write
\[
 z_j=\sum_{s\le j}x_s,\qquad H_j=\{v\ge1/j\},\qquad
 r_j=2f(j)/j,\qquad p_j=1/(j(j+1)).
\]
Thus $\mu(H_j)=z_j\le\ks_t$. In any class each omitted bit gives an
internal edge by adding it, and every internal edge occurs exactly
once in this count. The average of twice the number of omissions in
a size $j$ class is at most $r_j$.

\begin{proposition}\label{score}
For every positive integer $\ell$, take $c\in[0,c(b)]$ with $b$ as
in Lemma~\ref{order}, and let $\tau_{\ell j}=\min(1,(2-j/\ell)_+)$.
Then
\begin{align}
 S_E(a)&\le \sum_{j\ge1} x_j A_{\ell j}
          -\sum_{j\ge\ell}p_j(\phi(z_j)-2z_j),\label{cut}\\
 A_{\ell j}&=\frac{a+(1-c\tau_{\ell j})r_j}{j}
                       -\frac{2}{\max(j,\ell)}.\nonumber
\end{align}
\end{proposition}
\begin{proof}
At $\lambda=1/\ell$ subtract the boundary paid by
\eqref{trunc} and \eqref{column} from the positive term of
\eqref{sign}, summed over all directions. This leaves at most
$(1-c\tau_{\ell j})r_j x_j/j$ for size $j$.
The remaining boundary is $\bd\min(v,1/\ell)$ by additivity
of the drops on decreasing edges. Its layer expansion is
$\sum_{j\ge\ell}p_j\bd H_j$. Apply edge isoperimetry and use
$\sum_{j\ge\ell}p_j z_j=\sum_j x_j/\max(j,\ell)$. Finally,
$m_E=\sum_j x_j/j$.
\end{proof}

When $a\ge3$, taking $\ell=1$ and using $r_j\le j-1$ and
\eqref{small} gives
\begin{equation}\label{late}
 S_{E_t}(a)\le (a-2)\ks_t .
\end{equation}
For the first four sections we use the following bounds.

\begin{lemma}\label{six}
Each line gives an upper bound on $S_{E_t}(a)$ under the indicated
conditions. A blank entry imposes no further condition beyond the
complete order.
\[
\begin{array}{ccccc}
\toprule
 & a & \text{upper bound on }\ks_t\text{ required}
      & \text{lower bound on }\ks_{t+1}\text{ required}
      & \text{score bound}\\
\midrule
 A&4/3&&&67/2000\\
 B&1/3&&&1/100\\
 C&7/3&&&139/1000\\
 D&1/3&&7/24&7/1000\\
 E&7/3&3/10&&63/500\\
 G&4/3&7/24&3/10&11/400\\
\bottomrule
\end{array}
\]
\end{lemma}

\begin{proof}
Section~\ref{certificate} gives the finite verification of
\eqref{cut} used here. Each bound applies to all the indicated
ideals with the same ambient values of $\ks_t,\ks_{t+1}$.
Integration proves the weighted statement.
\end{proof}

\section{Summing the sections}\label{sum}
Suppose now that a complete order exists and all signs are
nonnegative. Put $B_*=\sum_{i>1}t_i$. A row in $E_t$ contributes
to $B_*+L\alpha$ with coefficient
\[
 2|x|-(n-t)+a_t,\qquad a_1=L,\qquad a_t=L+t-3\quad(t\ge2)
\]
before normalization and weighting. The top row has coefficient
$n-1+L$.

For $n\ge9$ use the letters of Lemma~\ref{six} for the upper bounds.
Use $A$ for the first section. For sections two through four take
$(D,A,C)$ if $\ks_3\ge7/24$, $(B,A,E)$ if $\ks_3<7/24$ and
$\ks_4\le3/10$, and $(B,G,C)$ otherwise. In order, the values
of
\[
 \frac1L\left(\frac A2+\frac{U_2}4+\frac{U_3}8+
                 \frac{U_4}{16}+\frac{L+1}{48}\right)
\]
are $5759/96000$, $11509/192000$, $5759/96000$.
The last summand inside the parentheses is
$\sum_{t\ge5}2^{-t}(L+t-5)/3$ by a geometric series.
The terms with $t\ge n-1$ in this series sum to
$2^{-n}4(n+L-5)/3$. Remove them since the last two sections are
empty. For $5\le t\le n-2$, the bound
$2^{n-t}\ks_t\le\lfloor 2^{n-t}/3\rfloor$ in \eqref{late}
saves a further $2^{-n}R_n/3$. Adding the top row gives
\begin{equation}\label{total}
 2^n(B_*+L\alpha)\le LP2^n+(17-n-L-R_n)/3 .
\end{equation}
Here $R_9=28/3$ and $R_n$ is increasing, as seen by indexing by
$n-t$. Thus $\alpha<P$.

For a strict counterexample to the unweighted conjecture first
adjoin $\varnothing$ to $\F$ if necessary. Every sign of the dual
is positive, so the order is complete by Lemma~\ref{order}, and
$2^n B_*\ge\epsilon(n-1)$ by parity. Substitution in \eqref{total}
proves Theorem~\ref{margin}.

\subsection{Seven and eight points}
We work before division by $2^n$. A nonempty ideal in a section
contains the empty tail. A shadow of size at most ten has at most
one triple, since two use at least twelve subsets. It has at most
five pairs, since six pairs need at least four points. With a triple
it has at most four pairs, since each pair beyond the three internal
ones uses at least one outside point. A shadow of size at most five
has at most one pair and no triple.

For $n=8$ the caps on the first six shadow sizes are
$42,21,10,5,2,1$. For the third section the coefficient is
$2|x|-11/3$. The empty tail pays for all positive terms by the
counts just given. In the fourth section the coefficient is
$2|x|-5/3$, so the score before normalization is at most $5/3$,
allowing one pair and three singletons. Thus the total including
the top is at most
\[
 7+L+128A+64B+0+5/3+2L+(1+L)<LP2^8.
\]
For $n=7$ the caps are $21,10,5,2,1$. The second and third sections
contribute at most zero, since the empty tail covers the only possible
positive term in each. The fourth and fifth contribute at most $2/3$
and $4/3$, using the caps directly. The first contributes at most
$2/3$ by the small check in Section~\ref{certificate}. The total
is at most $6+L+2/3+2/3+4/3=10<LP2^7$. These comparisons apply on
every weight level, so again $\alpha<P$.

\section{When the order stops}\label{rigidity}
We prove the weighted assertion of Theorem~\ref{main} by induction
on the number of coordinates, using the stronger threshold $P$.
Assume $\alpha\ge P$ and $t_i\ge0$ for every $i$. The zero-dimensional
case is immediate. The row $I$ must be present. Otherwise add it
with positive weight at most the smallest weight, making all signs
positive. This forces a complete order, impossible in dimensions at
least seven by Section~\ref{sum}. In smaller dimensions, a row
$I-i$ prevents a positive sign at $i$ by intersecting rows containing
$i$ with $I-i$. A row $I-\{i,j\}$ similarly pairs rows containing both
with rows containing neither, preventing $t_i+t_j>0$. With these rows
excluded, every proper nonempty row has size at most $n-3\le n/2$,
and $\varnothing$ offsets $I$ in the total sign.

If two points have identical columns on $\D$, remove one, keeping
all weights. The density doubles, the other signs stay nonnegative,
and inclusion is reflected by this projection. The induction
conclusion lifts by putting the removed point into its twin's block.
We may therefore assume there are no such twins, and must prove that
$\D$ is the full cube with constant weight.

If $I-i$ is present, pairing as above forces the two faces at $i$ to
coincide with equal weights. Project away $i$ and use induction.
If $I-\{i,j\}$ is present, let $D_{ab}$ be the sections according
to the two bits. We have $D_{11}\subseteq D_{00}$ and the weights
on corresponding $00$ rows are at least those on $11$ rows.
Since $t_i+t_j\ge0$, equality holds for the sections and the weights.
The remaining two sections are ideals of $D_{00}$. Indeed they lie
in $D_{00}$ by intersection, and one can intersect with any smaller
trace in $D_{11}$. Average the four weights at each trace, counting
absent rows as zero. This gives a decreasing weight on $D_{00}$.
Rescale at its empty row to obtain density at least $\alpha$ and
retain nonnegative signs. The remaining columns have no twins, so
induction gives a full cube and constant average. All four summands
are decreasing and hence constant separately. Either a full
single-one section gives a row missing just one point, already
handled, or the two columns are twins.

In dimensions at most six this finishes the argument. Indeed, in the
absence of the rows just treated, equality in the total sign requires
all proper nonempty rows to have size $n/2$ with $n=6$, if there
are any. Distinct such rows are disjoint by intersection closure.
This forces twins for $n\ge2$, and $n=1$ already has a row missing
one point.

For $n\ge7$ the order stops, by Section~\ref{sum}. Use the notation
$A,S$ of Lemma~\ref{order}. If $A\ne\varnothing$, the vanishing
of $B_{ij}(0)$ for $i\in S,j\in A$ implies
\[
 x(y\cup S)\cap A=x(y)\cap A\qquad(y\subseteq I).
\]
Indeed, $v$ is strictly positive everywhere since $I$ is present.
If adding one bit of $S$ introduced any point of $A$ into the
closure, that edge would give a positive term. For each trace $a$
of $\D$ on $A$ we have $x(a)\cap A=a$, so $a\cup S$ is a row.
Consequently the fibers on $S$ are nested under inclusion of the
traces, with the smaller trace having the larger fiber, by
intersection with $a\cup S$. Average over $S$, counting missing
rows as zero, and normalize at the empty trace. The projected family
is intersection-closed with decreasing weights, nonnegative signs,
density at least $\alpha$ and no twins. Induction gives every trace
on $A$. In particular $I-i$ is present for $i\in A$, a contradiction.

Finally suppose $A=\varnothing$. Then all signs are zero, and every
inequality \eqref{column} at $\lambda=0$, $b=1/3$ is an equality by
the proof of Lemma~\ref{order}. For each $j$ the increasing event
$F_j$ complementary to $K_j^\varnothing$ is nonempty because $I-j$
is absent. Lemma~\ref{compression} gives $\bd F_j=\mu(F_j)$.
By \eqref{harper} the minimum boundary strictly exceeds $z$ for
$0<z<1/2$. Hence $K_j^\varnothing$ is an optimal downset of density
at most $1/2$.

Every such downset in positive dimension misses a point of its
ground set. To see this, suppose it has full support, and split its
$d$-cube into faces of sizes $a\ge b'>0$ in the downset. For $d=1$
this is impossible. For $d\ge2$ the lower face has full support on
$d-1$ bits. If $a\le2^{d-2}$, it fails to be optimal by induction.
Otherwise write $a=2^{d-2}+s$ with $s>0$. Since $s+b'\le2^{d-2}$,
binary counting gives
\[
 f(a+b')-f(a)-f(b')-b'=f(s+b')-f(s)-f(b')>0.
\]
Here $f(u+v)\ge f(u)+f(v)+\min(u,v)$ follows by putting nested
binary initial segments on parallel faces. In either case even the
maximum $b'$ crossing edges cannot yield optimality.
A point $i$ missing from $K_j^\varnothing$ occurs only in rows
containing $j$. Both columns have frequency $1/2$, so positivity of
the weights gives twins. This contradiction completes the induction.

In the uniform assertion of Theorem~\ref{main}, adding a missing
empty set would make all signs strictly positive if no strict
majority existed. This proves that assertion too.

\begin{corollary}\label{padding}
If $\F$ is a strict counterexample of size $s$ and maximum degree
$d$, then $2(s-d)<P2^n$.
\end{corollary}
\begin{proof}
Add $s-2d$ missing sets in reverse inclusion order. There are enough
because $s-d\le 2^{n-1}$. Union closure is preserved and no degree
can exceed half the enlarged size. At least one degree is strictly
below half since each added set is proper. The weighted assertion
just proved at threshold $P$, with constant weights, gives the claim.
\end{proof}

\section{The rational certificate}\label{certificate}
The ancillary directory \texttt{anc/} contains the checker
\texttt{check.py} and its input \texttt{certificate.json}. From that
directory, run \texttt{python3 -IBS check.py} with Python 3.10 or later.
The checker uses only the standard library. No floating point decisions or optimization
software are required for verification.

\paragraph{Boundary profile.}
Set $\psi_0(z)=\min(2x,1-x)$ with $x=\min(z,1-z)$ and iterate
$\psi_{q+1}(z)=x+\psi_q(2x)/2$. By \eqref{small} and \eqref{harper}
these are lower bounds on $\phi$, using unused coordinates as needed.
Each is piecewise linear, with knots among
\[
 \{2^{-q}(i+t): 0\le i<2^q,\quad
             t\in\{0,1/3,1/2,2/3,1\}\}.
\]
For an upper bound $h\le1/3$ on $\ks_t$, include $h$ as the final
knot and restrict the grid to $[0,h]$. Put $D(z)=\psi_q(z)-2z$.
The checker verifies $D\ge0$ on this interval. For a lower bound $b$
on the inherited shadow densities from Lemma~\ref{order}, use
\[
 c=\min\left(1,\inf_{0<z\le1-b}\psi_q(z)/z\right).
\]
It suffices to test the positive knots and the endpoint $1-b$,
since a ratio of affine functions is monotone on each open piece.

\paragraph{Averaging cuts.}
A leaf of the certificate gives nonnegative weights on cut indices
$1\le\ell\le512$, normalized to probabilities $\lambda_\ell$.
Write $a_j=\sum_\ell\lambda_\ell A_{\ell j}$ and
$e_j=p_j\sum_{\ell\le j}\lambda_\ell$. Retain boundary corrections
only up to an integer $H<512$. Set
\[
 M=\max\left(0,\frac{a+9-2}{512},
                   \max_{H<j\le512}a_j\right).
\]
This bounds every coefficient beyond $H$. Indeed $2f(j)/j\le\log_2 j$
by the cube edge bound or by splitting into two faces and using
$-x\log_2 x-(1-x)\log_2(1-x)\ge2\min(x,1-x)$ in the induction.
For $j>512$ use $a_j\le(a+\log_2 j-2)/j$, decreasing there.
Replace $a_{H+1}$ by $M$. The weighted average of \eqref{cut} gives
\begin{equation}\label{dp}
 S_E(a)\le Mh+
 \sum_{j=1}^{H}\big((a_j-a_{j+1})z_j-e_jD(z_j)\big),
 \qquad 0\le z_1\le\cdots\le z_H\le h .
\end{equation}
This uses only $\sum_{j>H}x_j\le h-z_H$. In particular no assumption
on the number of generators is made in the finite calculation.

\paragraph{Range and tree format.}
In the order of Lemma~\ref{six}, each table is a list of records
$(h,q,H,\text{tree})$ of increasing right endpoints $h$. On the
first range take $b$ from the lower bound on $\ks_{t+1}$, or zero
if blank. Thereafter use the preceding $h$ as $b$, by the bound
from $\ks_t$. The final endpoint is the required upper bound on
$\ks_t$, or $1/3$. In particular the last table uses $b=3/10$
with $h=7/24$.

The tree partitions the ordered region in \eqref{dp}. A branch
$(j,s,\text{left},\text{right})$ splits at $z_j$ equal to knot $s$,
numbering knots from zero. Both children include the split point.
The left child imposes the new upper bound through index $j$,
the right child the new lower bound from $j$ on. A leaf starts
with zero, followed by pairs of cut indices and positive integers
giving their relative weights.

It suffices to maximize \eqref{dp} over knot values. On each product
of knot intervals intersected with the order constraints, the
objective is affine. At a vertex any block of equal variables not
at a knot could be moved slightly in either direction, which is
impossible. The checker takes prefix maxima on the ordered list of
knots. For each $j$, add the $j$th summand at every allowed knot
to the previous maximum ending at or below that knot, then take
prefix maxima again. This calculates the exact maximum on the leaf.
The numbers of leaves in table order are
$671,1653,52,48,12,137$. All $2573$ upper bounds pass.

\paragraph{Six-bit section.}
For the first section at $n=7$ a nonempty weight ideal contains
$\varnothing$, whose class has size one. List all class sizes as
$1=j_1\le\cdots\le j_s$ with $k=\sum_u j_u\le21$. There are
$2714$ such lists. Put $Z_u=\sum_{v\le u}j_v$, $Z_0=0$ and
$Q(m)=6m-2f(m)$. Use
$c=\min(1,\min_{1\le m\le64-k}Q(m)/m)$ since the first shadow
has density at least $k/64$. The unnormalized sign sum is at most
\[
 \sum_{u=1}^s\left[(1-c\tau_{\ell j_u})r_{j_u}-
 \frac{Q(Z_u)-Q(Z_{u-1})}{\max(j_u,\ell)}\right].
\]
This is the same truncation with the exact boundary, telescoped
across the successive classes. Equal sizes have equal denominators.
Round down to an even integer, since each row has an even sign sum.
For each list some $\ell\in\{1,\dots,5\}$ gives at most $2/3$
after adding $Ls$. This finishes the numerical proof.

\paragraph{Finding the certificate.}
One can search for the weights independently on each leaf.
In \eqref{cut}, replace $D$ on the current range of each $z_j$ by
its lower convex envelope. Maximizing a common lower bound for
the resulting right sides subject to the order and range constraints
is a linear program. Dual weights on the cut constraints suggest
a convex combination. If the bound is too high, split a range where
the convex envelope loses much of the boundary correction.
We used floating point linear programming for this search. The
certificate stores only the subdivision and integer weights. The
verification in \eqref{dp} uses the original piecewise linear lower
profile and exact arithmetic throughout.

\paragraph{Additional checks.}
For a separate test of Lemma~\ref{transfer}, we enumerated the
$5096$ nonempty labelled intersection-closed families on one through
four bits. We computed closures directly, tested the inequality in
each direction with weights $1$ and $2^{d-|X|}$, and used zero
and all breakpoints $1/J_X,2/J_X$ for $\lambda$. All $214246$
comparisons passed. This check is independent of the proof above.

\paragraph{Provenance.}
Christopher D. Long directed the research. OpenAI ChatGPT and Codex
assisted with the mathematics, verification and writing. The text
is primarily AI-generated. The author reports having checked and
understood all parts.

\end{document}